\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,microtype,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={Frustration-free spin rings at a single prescribed length},pdfauthor={Naoto Shiraishi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ii}{\mathrm i}

\newcommand{\Span}{\operatorname{span}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\op}{\mathrm{op}}
\newcommand{\cyc}{\mathrm{cyc}}

\newcommand{\cT}{\mathcal T}
\newcommand{\cG}{\mathcal G}
\newcommand{\cH}{\mathcal H}

\setlist{itemsep=3pt,topsep=5pt}
\title{No cutoff for frustration-freeness of spin chains with periodic boundary condition}
\author{Naoto Shiraishi\\[2pt]
\small Graduate School of Arts and Sciences, The University of Tokyo,\\[-1pt]
\small 3-8-1 Komaba, Meguro-ku, Tokyo 153-8902, Japan}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Can frustration-freeness on a sufficiently large spin chain with the periodic boundary condition guarantee
frustration-freeness on arbitrarily large rings when the local dimension is fixed?
We answer this question negatively. For every integer $L\geq2$, we construct a
translation-invariant nearest-neighbor projector interaction on local dimension
$42$ whose periodic Hamiltonian is frustration-free only at length $L$.
Thus finite, nonempty sets of
frustration-free ring lengths have no dimension-dependent upper bound.
The construction combines a fixed five-dimensional constraint with a boundary
consistency condition that selects one length, followed by blocking two sites.
We give a complete proof using theta-function identities and finite-dimensional
linear algebra. We also distinguish this obstruction from the existing finite
test for frustration-freeness at every length and from restrictions imposed by
homogeneous matrix product states. In particular, the constructed ground spaces
contain site-dependent matrix product states of bond dimension two.
A rational variant in dimension $34$ follows by substituting a background
lemma from the recent literature.
\end{abstract}

\section{Introduction}
Frustration-free Hamiltonians admit states that minimize every local interaction
simultaneously. Their local constraints provide direct access to ground states,
but the existence of a simultaneous solution can depend on the boundary
conditions and system size. Matrix product states (MPS) and their parent
Hamiltonians supply a particularly effective framework for studying this
compatibility problem in one dimension~\cite{PGVWC2007}.
The converse question is less restrictive: what can be inferred about
frustration-freeness from the physical local dimension alone, without assuming
an MPS description shared by different system sizes?

For open chains, a finite-size principle gives a strong answer.
The general graph-sequence theorem of Ref.~\cite{Shiraishi2026}, specialized to
paths, provides a finite length depending only on the local dimension such that
frustration-freeness at that length implies frustration-freeness at all lengths.
Two ingredients enter this result: finite generation of the polynomial
constraints expressing a nontrivial common kernel, and monotonicity under
restriction to shorter open chains.

Rings lack the latter monotonicity. An alternating classical constraint, for
example, admits solutions on even rings but not on odd rings. This familiar
parity obstruction does not exclude a weaker possibility: perhaps a sufficiently
large frustration-free ring always guarantees frustration-free rings of
unbounded size. Classical nearest-neighbor constraints satisfy this weaker
property without any threshold, since a permitted cyclic word can be repeated.
Canonical MPS blocks also exhibit recurring lengths determined by their
periods~\cite{PGVWC2007}. These observations motivate asking whether a comparable
continuation principle follows from a bound on the physical local dimension.

Here we show that it does not. At the fixed local dimension $d=42$, the set of
frustration-free ring lengths can be any prescribed singleton $\{L\}$.
The interaction is independent of the actual ring length $N$; only the chosen
target $L$ enters its definition. Its open chains remain frustration-free at
every length. The result therefore isolates an obstruction created by closing
the chain, rather than by a failure of the bulk constraints to admit long
solutions.

The proof has three parts. First, we construct a fixed local constraint on five
states for which the open zero space has dimension $5n$ at length $n$, while
every periodic zero space vanishes. Second, we introduce two copies of this
constraint and three additional local states. Local relations eliminate sectors
with more than one pair of additional states. In the remaining sector, two ways
of imposing the closing condition agree only when a scalar parameter matches
the length. Finally, we block two sites and compress to the allowed two-site
space, obtaining a nearest-neighbor projector on dimension $42$.

Two comparisons clarify the scope of the result. It does not contradict the
finite test for frustration-freeness at \emph{every} periodic length proved in
Ref.~\cite{Shiraishi2026}: that test requires all sizes in an initial interval,
whereas the continuation question starts from one large size. Nor can a general
classification of frustration-free Hamiltonians be read directly from the MPS
canonical form. We state the relevant MPS results with their hypotheses and
derive a precise obstruction for homogeneous tensors. At the same time, we
show that the present ground spaces contain MPS with site-dependent tensors and
bond dimension two. The distinction between physical dimension, bond dimension,
and homogeneity is therefore essential.

A recent preprint by Ercan~\cite{Ercan2026} studies algorithmic questions about
the existence of frustration-free rings, using an elliptic-curve constraint
that also separates open and periodic chains. The family in its Proposition~4
has a set of allowed lengths closed under positive integer multiplication.
Our construction instead realizes an isolated length, and supplies an explicit
dimension bound and the full zero-space dimension. The self-contained proof
in dimension $42$ is independent of that preprint. A separate refinement in
Section~\ref{sec:rational} explicitly invokes its background lemma and gives
a rational projector in dimension $34$. Neither statement asserts
an undecidability result.

\subsection{Ai declaration}

The human contributor put the problem settings and the direction of possible proofs and supervise various attempts of chatGPT (GPT-5.6 Sol and GPT-6 Astra) from August to October of 2026.
After a number of trials, chatGPT finally found the main results.
When I organized the result, I found the submission of Ercan~\cite{Ercan2026}.
Using this result, the required local dimension can be reduced from 42 to 34, which is commented in Section~\ref{sec:rational}.

The manuscript is mainly written by chatGPT  (GPT-6 Astra) with human supervising.

\section{Setting and main result}\label{sec:main}
Let $\cH=\C^d$, and let $P$ be a nonzero orthogonal projector on
$\cH\otimes\cH$. We regard $P$ as the projector onto the \emph{allowed} local
space, so the interaction is $h=I-P$. For $N\geq2$, define
\begin{align}
 H_N^{\op}(P)&=\sum_{j=1}^{N-1}(I-P)_{j,j+1},\label{eq:Hopen}\\
 H_N^{\cyc}(P)&=\sum_{j=1}^{N}(I-P)_{j,j+1},\qquad N+1\equiv1.
 \label{eq:Hcyc}
\end{align}
The last term acts on the ordered pair $(N,1)$ with the same ordering of the
local factors as every other term. For $N=2$ this convention imposes both
$(1,2)$ and $(2,1)$ constraints. All conclusions remain valid on ordinary rings
with $N\geq3$ by restricting to targets $L\geq3$.

\begin{definition}[Frustration-free lengths]
The open and periodic zero spaces and the set of periodic frustration-free
lengths are
\begin{align}
 \cG_N^{\op}(P)&=\ker H_N^{\op}(P),&
 \cG_N^{\cyc}(P)&=\ker H_N^{\cyc}(P),\label{eq:Gspaces}\\
 S(P)&=\{N\geq2:\cG_N^{\cyc}(P)\neq\{0\}\}.
 \label{eq:S}
\end{align}
\end{definition}
Positivity makes these kernels the intersections of the local allowed spaces.
Since each local term has minimum zero in the construction below,
frustration-freeness is equivalent to a nonzero zero-energy space.

\begin{theorem}[A single prescribed length]\label{thm:main}
For every integer $L\geq2$, there is an orthogonal projector $P_L$ on
$\C^{42}\otimes\C^{42}$ such that
\begin{equation}\label{eq:main}
 S(P_L)=\{L\},\qquad
 \dim\cG_L^{\cyc}(P_L)=20L(L-1).
\end{equation}
Moreover, $\cG_N^{\op}(P_L)\neq\{0\}$ for every $N\geq2$.
The matrices are specified exactly by convergent Gaussian series and
finite-dimensional kernel and orthogonal-projection operations.
\end{theorem}

\begin{corollary}[No upper bound on finite sets of allowed lengths]
At $d=42$, there is no finite constant $C(d)$ such that every projector with
finite, nonempty $S(P)$ satisfies $\max S(P)<C(d)$. Equivalently, no such
constant can make
\begin{equation}\label{eq:nocutoff}
 N\geq C(d),\quad N\in S(P)
 \quad\Longrightarrow\quad S(P)\text{ is unbounded}
\end{equation}
valid for all projectors. There is also no single test length $C(d)\geq2$
for which $C(d)\in S(P)$ guarantees that $S(P)$ is unbounded.
\end{corollary}
\begin{proof}
Choose $L\geq C(42)$ for the first assertion and $L=C(42)$ for the second.
\end{proof}

The same obstruction holds for every $d>42$: embed the allowed space
$\im P_L$ into $\C^d\otimes\C^d$ and forbid all components involving the
additional local states. This leaves the periodic zero spaces unchanged.

\subsection{Which cutoff fails?}
The following specialization records precisely the existing result used for
comparison.

\begin{lemma}[Finite tests for all lengths; Ref.~\cite{Shiraishi2026},
Theorem S.3 and its boundary-condition specialization]\label{lem:knowncutoff}
For fixed $d$ and the fixed nearest-neighbor interaction pattern, there are
finite integers $C_{\op}(d)$ and $C_{\cyc}(d)$, independent of $P$, such that
\begin{align}
 \cG_{C_{\op}(d)}^{\op}(P)\neq\{0\}
 &\ \Longrightarrow\ \cG_N^{\op}(P)\neq\{0\}\quad\text{for every }N\geq2,
 \label{eq:opcutoff}\\
 \cG_N^{\cyc}(P)\neq\{0\}\quad(2\leq N\leq C_{\cyc}(d))
 &\ \Longrightarrow\ \cG_N^{\cyc}(P)\neq\{0\}\quad\text{for every }N\geq2.
 \label{eq:cyccutoff}
\end{align}
\end{lemma}
The universal quantifier in the hypothesis of \eqref{eq:cyccutoff} is decisive.
Theorem~\ref{thm:main} concerns the existence of a large isolated member of
$S(P)$, not the existence of a long initial interval contained in $S(P)$.
The polynomial finite-generation argument remains applicable to rings;
what fails is the continuation implication \eqref{eq:nocutoff}.

\section{A fixed constraint with open solutions and no periodic solutions}
\label{sec:background}
We first construct the background used throughout the proof. Set
$a=\sqrt2$ and $\Lambda=\Z+\ii\Z$. Let $V$ be the five-dimensional space
spanned by the entire functions
\begin{equation}\label{eq:theta-basis}
 f_r(z)=\sum_{k\in\Z}
 \exp\!\left[-\frac{\pi}{5}(5k+r)^2+2\pi\ii(5k+r)z\right],
 \qquad r=0,1,2,3,4.
\end{equation}
We declare this basis orthonormal. For $m\geq1$, define the linear map
\begin{equation}\label{eq:mu}
 \mu_m(u_1\otimes\cdots\otimes u_m)(z)
 =\prod_{j=1}^{m}u_j(z+(j-1)a),
 \qquad R=\ker\mu_2\subset V^{\otimes2}.
\end{equation}
The local allowed space is $R^\perp$. Write
\begin{align}
 J_m^{\op}&=\sum_{j=0}^{m-2}V^{\otimes j}\otimes R
                      \otimes V^{\otimes(m-j-2)},\label{eq:Jopen}\\
 B_m&=V^{\otimes m}/J_m^{\op},\qquad
 O_m^B=(J_m^{\op})^\perp,\label{eq:Bm}
\end{align}
with $B_0=\C$, $B_1=V$, and $J_1^{\op}=\{0\}$.
Let $J_m^{\cyc}$ include the additional insertion of $R$ on the ordered
pair $(m,1)$.

\begin{lemma}[Background constraint]\label{lem:background}
For every $m\geq1$,
\begin{equation}\label{eq:background-open}
 \ker\mu_m=J_m^{\op},\qquad
 \dim B_m=\dim O_m^B=5m.
\end{equation}
For every $m\geq2$,
\begin{equation}\label{eq:background-cyc}
 V^{\otimes m}/J_m^{\cyc}=\{0\}.
\end{equation}
\end{lemma}
A self-contained proof is given in Appendix~\ref{app:background}. Its main
steps are a Fourier-coefficient dimension formula, division by explicit
functions with simple zeros, and the comparison of determinants of matrices
of order at most three. The irrationality of $a$ ensures
$ma\notin\Lambda$ for every positive integer $m$, which makes the closing
relation remove the entire open quotient.

The constraint also has an explicit finite-matrix specification. For
$\ell=0,\ldots,9$ and $r,s=0,\ldots,4$, set
\begin{equation}\label{eq:M}
 M_{\ell,(r,s)}=
 \begin{cases}
 \displaystyle\sum_{k\in\Z}
 \exp\!\left[-\frac{2\pi}{5}(5k+r-\ell/2)^2
                +2\pi\ii a(\ell-5k-r)\right],
       &\ell\equiv r+s\pmod5,\\[2pt]
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
Appendix~\ref{app:background} proves that $R=\ker M$ and $\rank M=10$.
Consequently the allowed-space projector is
\begin{equation}\label{eq:background-projector}
 P_B=M^\dagger(MM^\dagger)^{-1}M.
\end{equation}
No numerical truncation is part of the definition or the proof.

\section{Selecting one periodic length}\label{sec:selector}
\subsection{Local relations}
We use two labeled copies of $V$ and three additional orthonormal states:
\begin{equation}\label{eq:X}
 X=V^{(0)}\oplus V^{(1)}\oplus\Span\{p,g,h\},\qquad \dim X=13.
\end{equation}
Write $x_1,\ldots,x_5$ for the basis \eqref{eq:theta-basis} with relabeled
indices. Assign a source and a target to each basis letter:
\begin{equation}\label{eq:arrows}
 \begin{array}{c|c}
 \text{letter}&\text{source}\longrightarrow\text{target}\\ \hline
 x_i^{(0)}&0\longrightarrow0\\
 x_i^{(1)}&1\longrightarrow1\\
 p&0\longrightarrow1\\
 g,h&1\longrightarrow0
 \end{array}
\end{equation}
These labels specify which letters can be adjacent; they are not additional
physical degrees of freedom.

Fix $t=2$ and let $\lambda>0$. The quadratic relation space $R_2(\lambda)$
is spanned by the following vectors:
\begin{enumerate}
 \item Every pair $uv$ for which the target of $u$ differs from the source of $v$.
 \item The copies of $R$ within $V^{(0)}\otimes V^{(0)}$ and
       $V^{(1)}\otimes V^{(1)}$.
 \item The transport relations, for $i=1,\ldots,5$,
 \begin{equation}\label{eq:transport}
  gx_i^{(0)}-t x_i^{(1)}g,\qquad hx_i^{(0)}-x_i^{(1)}h.
 \end{equation}
 \item The two relations
 \begin{equation}\label{eq:seams}
  pg-ph,\qquad gp-\lambda hp.
 \end{equation}
\end{enumerate}
There are also four cubic zero relations:
\begin{equation}\label{eq:cubic}
 R_3=\Span\{rps:r,s\in\{g,h\}\}.
\end{equation}
Words denote tensor products. A relation $u-cv$ requires allowed states to be
orthogonal to that vector; in a quotient calculation we write it as $u=cv$.

Let $C_n(\lambda)$ be the quotient of $X^{\otimes n}$ by all periodic
insertions of $R_2(\lambda)$ and $R_3$, for $n\geq3$. Its dual has the same
dimension as the periodic allowed-state space. Periodic insertions mean all
cyclic placements of the local relations. They do \emph{not} identify a word
with its rotations. In the final construction only $n=2N\geq4$ will occur.

\begin{proposition}[Exact length selection]\label{prop:selection}
For every $n\geq3$,
\begin{equation}\label{eq:selection}
 C_n(\lambda)\simeq
 \begin{cases}
 B_{n-2}^{\oplus n},&\lambda=t^{-(n-2)},\\
 \{0\},&\lambda\neq t^{-(n-2)}.
 \end{cases}
\end{equation}
\end{proposition}

\subsection{Eliminating the other sectors}
A word with a noncomposable adjacent pair vanishes in the quotient. In a
cyclically composable word, the number of $p$ letters equals the total number
of $g$ and $h$ letters. Denote this number by $k$. Every relation preserves
$k$ and the individual positions of the $p$ letters, so these sectors can be
analyzed separately.

If $k=0$, the word lies entirely in one background copy. Its periodic quotient
vanishes by Lemma~\ref{lem:background}.

If $k\geq2$, take two consecutive return letters $r,s\in\{g,h\}$ in cyclic
order. The segment between and including them has the form
\begin{equation}\label{eq:two-returns}
 r\,v^{(0)}\,p\,u^{(1)}\,s.
\end{equation}
Move $r$ to the right through $v^{(0)}$ and $s$ to the left through $u^{(1)}$
using \eqref{eq:transport}. Up to a nonzero scalar this produces
$v^{(1)}rpsu^{(0)}$, which vanishes by \eqref{eq:cubic}.
The two return letters occupy distinct sites, so this argument does not apply
to the sector $k=1$.

\subsection{The remaining sector and the consistency equation}
Suppose $k=1$ and fix the position of $p$. Reading from that position, every
surviving word is of the form
\begin{equation}\label{eq:one-pair}
 p\,u^{(1)}\,r\,v^{(0)},\qquad r\in\{g,h\},\qquad |u|+|v|=m=n-2.
\end{equation}
Moving the return letter to the final position shows that the sector is spanned
by $p w^{(1)}g$ and $p w^{(1)}h$. The background relations allow $w$ to be
regarded as an element of $B_m$.

There are two ways to compare these spanning vectors. Moving $g$ to the left
through all $m$ background letters, using $pg=ph$, and moving $h$ back gives
\begin{equation}\label{eq:path1}
 p w^{(1)}g=t^{-m}p w^{(1)}h.
\end{equation}
The relation on the closing pair gives instead
\begin{equation}\label{eq:path2}
 p w^{(1)}g=\lambda p w^{(1)}h.
\end{equation}
Thus the entire sector vanishes unless $\lambda=t^{-m}$. In the consistent
case its dimension is at most $\dim B_m$.

To prove that no further condition reduces this dimension, define
\begin{align}
 F(pu^{(1)}hv^{(0)})&=[uv]\in B_m,\label{eq:Fh}\\
 F(pu^{(1)}gv^{(0)})&=t^{-|u|}[uv]\in B_m.\label{eq:Fg}
\end{align}
Set $F=0$ on noncomposable words in this fixed-$p$ sector.
Background relations map to adjacent background relations in $B_m$.
For the $g$ transport relation, the weights on the two sides are
$t^{-|u|}$ and $t\,t^{-(|u|+1)}$, hence agree; the $h$ relation is immediate.
The relation $pg=ph$ occurs at $|u|=0$, and $gp=\lambda hp$ occurs at
$|u|=m$, where consistency gives $t^{-m}=\lambda$.
The cubic relations contain two return letters and do not occur in this sector.
Every nonzero relation preserves the source and target of its segment, so an
incompatible external context cannot introduce an extra relation among
composable words. Therefore $F$ descends to the quotient.
It maps $p w^{(1)}h$ to $[w]$, proving that the dimension bound is attained.
The $n$ possible positions of $p$ belong to distinct sectors. This proves
Proposition~\ref{prop:selection}.

\subsection{Explicit zero-energy vectors}\label{sec:explicit-states}
An equivalent state-space description will be useful below. Fix a position $j$
for $p$. Let $I_{j,b,r}:V^{\otimes m}\to X^{\otimes n}$ place the factors,
in cyclic order from $j$, as
\begin{equation}\label{eq:placement}
 p,\quad b\text{ background letters of type }1,\quad r,\quad
 m-b\text{ background letters of type }0,
 \qquad 0\leq b\leq m.
\end{equation}
For $f\in O_m^B$, set
\begin{equation}\label{eq:state}
 \Psi_j(f)=\sum_{b=0}^{m}
 \left(I_{j,b,h}f+t^{-b}I_{j,b,g}f\right).
\end{equation}
The local transport relations require the $h$ amplitudes to be independent
of $b$ and the $g$ amplitudes to acquire the factor $t^{-1}$ at each step.
The first relation in \eqref{eq:seams} fixes their relative normalization;
the second becomes
\begin{equation}\label{eq:state-consistency}
 (t^{-m}-\lambda)f=0.
\end{equation}
Conversely these conditions and $f\in O_m^B$ satisfy every local relation.
The placements have mutually orthogonal images, so
\begin{equation}\label{eq:state-norm}
 \|\Psi_j(f)\|^2=
 \left(m+1+\sum_{b=0}^{m}t^{-2b}\right)\|f\|^2.
\end{equation}
Thus \eqref{eq:state} is an injective parametrization of each fixed-$p$ zero
sector at the selected length. It also proves existence directly, without
inferring it solely from the consistency equation.

\section{A nearest-neighbor projector on dimension 42}\label{sec:blocking}
Let $O_r(\lambda)\subset X^{\otimes r}$ be the open allowed space for the
quadratic and cubic relations above. For $r=2$, only the quadratic relations
are imposed. Their independent sectors give
\begin{equation}\label{eq:dim42}
 \begin{array}{l|r}
 \text{sector of the two-site quotient}&\text{dimension}\\ \hline
 \text{two background letters in either copy}&2\dim B_2=20\\
 x_i^{(0)}p\text{ and }p x_i^{(1)}&10\\
 gx_i^{(0)}\sim t x_i^{(1)}g\text{ and }hx_i^{(0)}\sim x_i^{(1)}h&10\\
 pg\sim ph&1\\
 gp\sim\lambda hp&1\\ \hline
 \text{total}&42
 \end{array}
\end{equation}
Consequently $\dim O_2(\lambda)=42$ for every $\lambda>0$.

Choose an isometry $E_\lambda:\C^{42}\to O_2(\lambda)$.
Since $O_4(\lambda)\subset O_2(\lambda)\otimes O_2(\lambda)$, define
\begin{equation}\label{eq:P-def}
 W_\lambda=(E_\lambda^\dagger\otimes E_\lambda^\dagger)O_4(\lambda),
 \qquad P_\lambda=\text{orthogonal projector onto }W_\lambda.
\end{equation}

\begin{lemma}[Exact blocking]\label{lem:blocking}
For every $N\geq2$, $E_\lambda^{\otimes N}$ is an isometric isomorphism
from $\cG_N^{\cyc}(P_\lambda)$ onto the periodic allowed space of the
$2N$-site model in Section~\ref{sec:selector}.
\end{lemma}
\begin{proof}
An adjacent blocked pair imposes $O_4(\lambda)$ on one of the windows
$(1,2,3,4),(3,4,5,6),\ldots$, with indices interpreted cyclically.
Every consecutive pair or triple of original sites belongs to at least one
such window. Hence these windows impose exactly all original local constraints.
Conversely, an original allowed state lies in $O_2(\lambda)$ on every block
and in $O_4(\lambda)$ on every adjacent blocked pair, so it has a unique
preimage under the isometry. For $N=2$, the two ordered windows
$(1,2,3,4)$ and $(3,4,1,2)$ cover all constraints as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Set
\begin{equation}\label{eq:lambdaL}
 \lambda_L=2^{-(2L-2)},\qquad P_L=P_{\lambda_L}.
\end{equation}
Proposition~\ref{prop:selection} and Lemma~\ref{lem:blocking} imply
\begin{equation}\label{eq:iffL}
 \cG_N^{\cyc}(P_L)\neq\{0\}
 \quad\Longleftrightarrow\quad
 2^{-(2L-2)}=2^{-(2N-2)}
 \quad\Longleftrightarrow\quad N=L.
\end{equation}
At the selected length,
\begin{equation}\label{eq:ground-dim}
 \dim\cG_L^{\cyc}(P_L)=2L\dim B_{2L-2}
 =2L\cdot5(2L-2)=20L(L-1).
\end{equation}
For open chains, the states supported entirely in either background copy
satisfy the quadratic and cubic constraints for every length. Blocking these
states gives, in particular,
\begin{equation}\label{eq:open-lower}
 \dim\cG_N^{\op}(P_L)\geq2\dim O_{2N}^B=20N
 \qquad(N\geq2).
\end{equation}
The explicit finite-matrix realization below completes the specification of
the projectors.
\end{proof}

\subsection{Explicit matrix prescription}
Let $v_1,\ldots,v_{10}$ be an orthonormal basis of $R^\perp$ obtained from
\eqref{eq:background-projector}. The following vectors form an orthonormal
basis of $O_2(\lambda)$ and hence specify the columns of $E_\lambda$:
\begin{equation}\label{eq:E-basis}
 \begin{array}{c|r}
 \text{vector}&\text{number}\\ \hline
 v_\alpha^{(0)},\ v_\alpha^{(1)}&20\\
 \ket{x_i^{(0)}p},\ \ket{p x_i^{(1)}}&10\\
 (t\ket{gx_i^{(0)}}+\ket{x_i^{(1)}g})/\sqrt{t^2+1}&5\\
 (\ket{hx_i^{(0)}}+\ket{x_i^{(1)}h})/\sqrt2&5\\
 (\ket{pg}+\ket{ph})/\sqrt2&1\\
 (\lambda\ket{gp}+\ket{hp})/\sqrt{\lambda^2+1}&1
 \end{array}
\end{equation}
Define the forbidden-space projectors
\begin{equation}\label{eq:Q23}
 Q_2=I-E_\lambda E_\lambda^\dagger,\qquad
 Q_3=\sum_{r,s\in\{g,h\}}\ket{rps}\bra{rps}.
\end{equation}
The positive semidefinite matrix
\begin{equation}\label{eq:blocked-matrix}
 K_\lambda=(E_\lambda^\dagger\otimes E_\lambda^\dagger)
 \bigl((Q_2)_{23}+(Q_3)_{123}+(Q_3)_{234}\bigr)
 (E_\lambda\otimes E_\lambda)
\end{equation}
acts on $\C^{42}\otimes\C^{42}$. Its kernel is $W_\lambda$, because the
constraints on the internal pairs $(1,2)$ and $(3,4)$ are already imposed by
$E_\lambda$. Thus $P_\lambda$ is exactly the kernel projector of the
$1764\times1764$ matrix \eqref{eq:blocked-matrix}.
The final interaction is $I-P_\lambda$, not $K_\lambda$ itself.

Only $\lambda_L$ varies with the prescribed length. The background, the
thirteen letters, the transport factor, the four cubic relations, and the
blocking rule are fixed. The construction uses exact complex coefficients;
we do not claim that this particular projector has rational or algebraic
entries.

\subsection{A rational refinement using an alternative background}
\label{sec:rational}
The length-selection argument depends only on the dimensions of the open
background spaces and the absence of periodic solutions. It can therefore
be combined with the following separately cited result.

\begin{lemma}[Rational four-dimensional background;
Ref.~\cite{Ercan2026}, Lemma 3]\label{lem:rational-background}
There is an eight-dimensional rational subspace
$Y\subset\Q^4\otimes\Q^4$ such that, after complexification, the common
allowed space on an open chain of length $n\geq1$ has dimension $4n$,
whereas the corresponding periodic allowed space vanishes for every
$n\geq3$.
\end{lemma}
Here ``rational'' means that the subspace has a basis with rational
coordinates. The cited construction uses the elliptic curve
$y^2=x^3-2$, the point $(3,5)$, and a degree-four embedding.
We use only the statement of Lemma~\ref{lem:rational-background} in the
following refinement; Appendix~\ref{app:background} proves the independent
five-dimensional background used in Theorem~\ref{thm:main}.

\begin{corollary}[Rational refinement]\label{cor:rational}
Using Lemma~\ref{lem:rational-background}, for every $L\geq2$ there is a
rational orthogonal projector $\widehat P_L$ on
$\C^{34}\otimes\C^{34}$ such that
\begin{equation}\label{eq:rational-result}
 S(\widehat P_L)=\{L\},\qquad
 \dim\cG_L^{\cyc}(\widehat P_L)=16L(L-1),
\end{equation}
and its open chains are frustration-free at every length.
\end{corollary}
\begin{proof}
Use the forbidden space $Y^\perp$ as the background relation space in
Section~\ref{sec:selector}. There are now $2\cdot4+3=11$ letters, and
the allowed two-site space has dimension
\begin{equation}\label{eq:dim34}
 2\cdot8+4\cdot4+2=34.
\end{equation}
The selection proof uses background periodic lengths $n\geq3$ only, so
Lemma~\ref{lem:rational-background} suffices. After blocking, $n=2N\geq4$
and the same choice $\lambda_L=2^{-(2L-2)}$ selects $N=L$.
The dimension is $2L\cdot4(2L-2)=16L(L-1)$.

To retain rational coefficients during compression, use a rational basis
map $F:\Q^{34}\to O_2(\lambda_L)$, without requiring it to be an
isometry. It has the rational left inverse
\begin{equation}\label{eq:rational-left-inverse}
 G=(F^{\mathsf T}F)^{-1}F^{\mathsf T}.
\end{equation}
The space $\widehat W=(G\otimes G)O_4(\lambda_L)$ is rational.
If the columns of a full-column-rank rational matrix $A$ form a basis
of $\widehat W$, its orthogonal projector is
\begin{equation}\label{eq:rational-projector}
 \widehat P_L=A(A^{\mathsf T}A)^{-1}A^{\mathsf T}.
\end{equation}
The covering-of-windows proof of Lemma~\ref{lem:blocking} requires only
that the local basis map be invertible onto $O_2$, not that it preserve
the inner product. It therefore gives a linear isomorphism of the zero
spaces under $F^{\otimes N}$, proving all assertions.
\end{proof}

\section{Consequences for matrix product descriptions}\label{sec:mps}
\subsection{Product states and the role of coherence}
\begin{proposition}[No product zero state]\label{prop:no-product}
If a translation-invariant nearest-neighbor interaction has a nonzero product
zero state on a ring of length $N$, it has a product zero state at every
length $kN$, $k\geq1$. Consequently every nonzero vector in
$\cG_L^{\cyc}(P_L)$ is entangled.
\end{proposition}
\begin{proof}
For a product vector $u_1\otimes\cdots\otimes u_N$ in the common kernel,
each ordered pair $u_j\otimes u_{j+1}$ belongs to the local allowed space,
including $u_N\otimes u_1$. Repeating the sequence $k$ times uses precisely
the same allowed pairs. A product vector at the single allowed length in
Theorem~\ref{thm:main} would therefore give a contradiction.
\end{proof}
In particular, interactions diagonal in one fixed product basis cannot
realize a nonempty finite set $S(P)$. The consistency relations in
\eqref{eq:transport}--\eqref{eq:seams} use superpositions, which prevent
the repetition argument from applying.

\subsection{Precise MPS input from the literature}
A homogeneous periodic MPS is generated by one collection
$A=(A_1,\ldots,A_d)$ of $D\times D$ matrices:
\begin{equation}\label{eq:hom-mps}
 \ket{\psi_N(A)}=\sum_{i_1,\ldots,i_N}
 \tr(A_{i_1}\cdots A_{i_N})\ket{i_1\cdots i_N}.
\end{equation}
Write
\begin{equation}\label{eq:products}
 \mathcal M_\ell(A)=\Span\{A_{i_1}\cdots A_{i_\ell}\},\qquad
 \iota(A)=\min\{\ell\geq1:\mathcal M_\ell(A)=\Mat_D(\C)\},
\end{equation}
when this minimum exists. We call such a tensor primitive; it is often called
injective after blocking.

The following lemmas specify the results from earlier work needed here.
They are not classifications of the length sets of arbitrary local
Hamiltonians.

\begin{lemma}[Canonical blocks and extraction;
Ref.~\cite{PGVWC2007}, Theorems 4, 5, and 11]\label{lem:mps-canonical}
A homogeneous MPS admits a decomposition into irreducible canonical blocks
of total matrix dimension at most $D$. A block of dimension $D_\alpha$ has a
period $p_\alpha\leq D_\alpha$; its periodic vector vanishes unless
$p_\alpha$ divides $N$. Blocks of period one are primitive.

Suppose the surviving blocks are $b$ pairwise inequivalent primitive blocks
with injectivity indices at most $\ell_0$. If their sum is annihilated by
every translate of an $r$-site interaction and
\begin{equation}\label{eq:extraction-bound}
 N\geq3(b-1)(\ell_0+1)+r,
\end{equation}
then each block vector is annihilated separately. Proportional blocks can
first be combined and zero contributions discarded.
\end{lemma}

\begin{lemma}[Quantum Wielandt bound;
Ref.~\cite{Sanz2010}, Theorem 1]\label{lem:wielandt}
For a primitive tensor of matrix dimension $D$, let
$q=\dim\Span\{A_i\}$. Then
\begin{equation}\label{eq:wielandt}
 \iota(A)\leq(D^2-q+1)D^2\leq D^4,
 \qquad \mathcal M_\ell(A)=\Mat_D(\C)\quad(\ell\geq\iota(A)).
\end{equation}
The statement is invariant under a nonzero scalar rescaling and an
invertible similarity transformation, so canonical normalization does not
restrict its use.
\end{lemma}

The periodic decomposition is already present in Ref.~\cite{PGVWC2007}.
A uniform bound on the injectivity length was posed there as a conjecture;
Lemma~\ref{lem:wielandt} supplies the later bound needed for a
dimension-controlled comparison.

\begin{proposition}[Continuation from a primitive tensor]\label{prop:mps-cont}
Let $h\geq0$ be a nearest-neighbor interaction. Suppose a nonzero
$\psi_N(A)$ lies in its periodic common kernel, $\iota(A)<\infty$, and
$N-2\geq\iota(A)$. Then $\psi_M(A)$ is a nonzero periodic zero state for
every $M\geq\max\{2,\iota(A)\}$.
\end{proposition}
\begin{proof}
For $v=\sum_{ij}v_{ij}\ket{ij}\in(\ker h)^\perp$, contraction on the first
two sites gives
\begin{equation}\label{eq:mps-local}
 \tr(C_v A_{i_3}\cdots A_{i_N})=0\quad\text{for all }i_3,\ldots,i_N,
 \qquad C_v=\sum_{ij}\overline{v_{ij}}A_iA_j.
\end{equation}
The environment products span all matrices, so nondegeneracy of the trace
pairing implies $C_v=0$. These matrix identities annihilate every local
contraction of $\psi_M(A)$ at every length $M\geq2$.
For $M\geq\iota(A)$ the length-$M$ products span all matrices, and therefore
cannot all have zero trace. Hence $\psi_M(A)\neq0$.
\end{proof}

This continuation argument also appears in the proof of Theorem~5 of
Ref.~\cite{Sanz2010}. Together with block extraction, it gives the following
consequence without assuming uniqueness of the ground state.

\begin{corollary}[Homogeneous bond dimension at prime lengths]
\label{cor:hom-bond}
Let $L\geq3$ be prime. Any homogeneous periodic MPS representation of a
nonzero vector in $\cG_L^{\cyc}(P_L)$ has bond dimension
\begin{equation}\label{eq:hom-lower}
 D>\left(\frac{L-2}{6}\right)^{1/5}.
\end{equation}
Nonzero translation-invariant vectors in this space do exist.
\end{corollary}
\begin{proof}
Suppose $L\geq6D^5+2$, which in particular implies $D<L$.
In the canonical decomposition, a surviving period divides the prime $L$
and is at most $D$, so it must equal one. There are at most $D$ surviving
primitive blocks, each with injectivity index at most $D^4$.
The bound on $L$ implies both
\begin{equation}\label{eq:prime-size-bounds}
 L\geq3(D-1)(D^4+1)+2,\qquad L-2\geq D^4.
\end{equation}
Lemma~\ref{lem:mps-canonical} extracts a nonzero zero-energy block, and
Proposition~\ref{prop:mps-cont} continues it to arbitrarily large lengths.
This contradicts $S(P_L)=\{L\}$ and proves \eqref{eq:hom-lower}.
For existence of an invariant vector, take any nonzero state
\eqref{eq:state} and sum its translates by two original sites before
blocking. The summands have distinct positions of $p$ and are orthogonal,
so their sum is nonzero and invariant under translation by one blocked site.
\end{proof}

\subsection{Site-dependent bond dimension two}\label{sec:bond-two}
Bounding the bond dimension while allowing arbitrary site dependence is a
different condition, as the present model itself demonstrates.

\begin{proposition}[Small MPS with a marked position]\label{prop:bond-two}
For every $L\geq2$, the space $\cG_L^{\cyc}(P_L)$ contains a nonzero MPS
with site-dependent tensors of bond dimension two. Its minimal such bond
dimension is exactly two.
\end{proposition}
\begin{proof}
Set $m=2L-2$. For a complex number $z$, define
\begin{equation}\label{eq:evaluation-product}
 u_k(z)=\sum_{i=1}^{5}\overline{x_i(z+(k-1)a)}\ket{x_i},\qquad
 f(z)=u_1(z)\otimes\cdots\otimes u_m(z).
\end{equation}
The evaluation identity \eqref{eq:mu} implies $f(z)\in O_m^B$.
Choose $z$ for which all factors are nonzero; such a choice exists since
only finitely many discrete common-zero sets need be avoided.
Then $\Psi_1(f(z))$ in \eqref{eq:state} is nonzero and allowed.

Here is an explicit periodic MPS for this vector on the $m+2$ original
sites. Use a two-dimensional virtual space with matrix units
$e_{ab}=\ket{a}\bra{b}$, $a,b\in\{0,1\}$.
At site one set $A_p^{[1]}=e_{10}$ and all other matrices to zero.
For site $s+1$, $1\leq s\leq m+1$, set
\begin{align}
 A_{x_i^{(1)}}^{[s+1]}&=u_{s,i}e_{00},&
 A_{x_i^{(0)}}^{[s+1]}&=u_{s-1,i}e_{11},\label{eq:bond2-bg}\\
 A_h^{[s+1]}&=e_{01},&
 A_g^{[s+1]}&=t^{-(s-1)}e_{01},&
 A_p^{[s+1]}&=0.\label{eq:bond2-markers}
\end{align}
Here $u_{k,i}=\overline{x_i(z+(k-1)a)}$, also for $k=0,m+1$; the latter
values only multiply paths that do not contribute to the trace.
The coefficient $\tr(A_{i_1}^{[1]}\cdots A_{i_{m+2}}^{[m+2]})$
is nonzero only for a word with $p$ at site one and exactly one return
letter. If that letter follows $b$ type-$1$ letters, its coefficient is
the product coefficient of $f(z)$, multiplied by $1$ for $h$ and $t^{-b}$
for $g$. This is precisely \eqref{eq:state}.

Blocking and applying $E_{\lambda_L}^\dagger$ to each pair replaces these
matrices by
\begin{equation}\label{eq:bond2-blocked}
 \widetilde A_c^{[j]}=
 \sum_{\alpha,\beta=1}^{13}
 \overline{(E_{\lambda_L})_{(\alpha,\beta),c}}
 A_\alpha^{[2j-1]}A_\beta^{[2j]},\qquad c=1,\ldots,42.
\end{equation}
They remain $2\times2$ matrices. The state remains nonzero by
Lemma~\ref{lem:blocking}. Bond dimension one would give a product state,
which is excluded by Proposition~\ref{prop:no-product}.
\end{proof}

Thus a bound on physical dimension does not imply a uniform homogeneous MPS
description, and even a bound on the bond dimension of site-dependent MPS
does not give the proposed continuation principle. The low-dimensional
representation above singles out a site and uses tensors that vary along the
ring. This information is absent from a fixed homogeneous tensor. In
particular, the result is not an entanglement lower bound for arbitrary MPS
representations.

\section{Discussion}\label{sec:discussion}
The set of frustration-free ring lengths can consist of one arbitrarily large
integer even for a translation-invariant nearest-neighbor projector with
fixed local dimension. This failure of continuation is stronger than a
parity obstruction: the state at the selected length cannot be continued to
any other ring length. The open chains, by contrast, retain solutions at
every size.

The local mechanism separates two tasks. The background removes sectors
that could close without additional states, while the cubic relations remove
sectors with multiple pairs of such states. In the remaining sector the
closing relation measures the accumulated transport factor $2^{-(n-2)}$.
Matching this factor to one parameter selects the length. Blocking converts
the construction into a genuine nearest-neighbor projector model without
changing the zero spaces.

Several questions remain. The self-contained bound $42$, and the rational
bound $34$ obtained using Lemma~\ref{lem:rational-background}, are not claimed
to be optimal. Determining the smallest possible dimension and classifying
finite sets of allowed lengths at fixed dimension are natural next questions.
The present result concerns exact frustration-freeness.
It gives no uniform spectral-gap estimate or robustness statement under
perturbations of the selected parameter. Indeed, the equality
$\lambda=2^{-(n-2)}$ makes exact length selection sensitive to that parameter.

For MPS, the construction makes the relevant distinction concrete.
Canonical homogeneous blocks impose continuation constraints, quantified
here at prime lengths, whereas site-dependent bond dimension two is already
sufficient to represent a state at the isolated length. Neither this
representation nor fixed physical dimension supplies the structure needed
to infer frustration-freeness on larger rings.

\appendix
\section{Proof of the background lemma}\label{app:background}
This appendix proves Lemma~\ref{lem:background}, including quadratic
generation of every open relation and the disappearance of the entire
periodic quotient. The analytic ingredients are Fourier expansions,
locally uniformly convergent Gaussian series and infinite products, and
division by a function with simple zeros. No algebraic-geometric result
is assumed.

\subsection{A Fourier-coefficient dimension formula}
Let $A$ be a positive definite symmetric integral $g\times g$ matrix and
let $\eta\in\C^g$. Denote by $\cT(A,\eta)$ the space of entire functions
$F:\C^g\to\C$ satisfying, for every standard basis vector $e_j$,
\begin{align}
 F(z+e_j)&=F(z),\label{eq:T-real}\\
 F(z+\ii e_j)&=
 \exp\!\left[\pi A_{jj}-2\pi\ii(Az)_j+2\pi\ii\eta_j\right]F(z).
 \label{eq:T-imag}
\end{align}
For $g=1$, write $\Theta_q(\eta)=\cT((q),\eta)$.

\begin{lemma}[Dimension formula]\label{lem:theta-dim}
The space $\cT(A,\eta)$ has dimension $\det A$.
\end{lemma}
\begin{proof}
By \eqref{eq:T-real}, the variables $w_j=e^{2\pi\ii z_j}$ identify $F$
with a holomorphic function on $(\C^*)^g$. Its Laurent expansion gives
\begin{equation}\label{eq:fourier}
 F(z)=\sum_{\nu\in\Z^g}c_\nu e^{2\pi\ii\nu\cdot z}.
\end{equation}
Comparing coefficients in \eqref{eq:T-imag} yields
\begin{equation}\label{eq:coeff-recurrence}
 c_{\nu+Ae_j}
 =e^{-\pi A_{jj}-2\pi\nu_j-2\pi\ii\eta_j}c_\nu.
\end{equation}
Symmetry of $A$ makes these recurrences consistent. On each coset
$r+A\Z^g$, all coefficients are determined by $c_r$:
\begin{equation}\label{eq:coeff-all}
 c_{r+A\ell}=c_r
 \exp\!\left[-\pi\ell^{\mathsf T}A\ell
              -2\pi r\cdot\ell-2\pi\ii\eta\cdot\ell\right].
\end{equation}
There are $[\Z^g:A\Z^g]=\det A$ cosets, as follows for example from
Smith normal form. Conversely, every choice of their representative
coefficients gives an entire function: on a compact set of $z$ the absolute
values of its summands are bounded by
$\exp[-\pi\ell^{\mathsf T}A\ell+O(|\ell|)]$ times a constant.
Positive definiteness gives locally uniform absolute convergence, also
after any fixed number of derivatives. The functions associated with
different cosets have disjoint Fourier supports and are linearly independent.
\end{proof}

The defining identities imply
\begin{align}
 f\in\Theta_r(\alpha)&\ \Longrightarrow\
 f(\,\cdot+c)\in\Theta_r(\alpha-rc),\label{eq:theta-shift}\\
 \Theta_r(\alpha)\Theta_s(\beta)&\subset\Theta_{r+s}(\alpha+\beta),
 \label{eq:theta-product}\\
 \bigotimes_{j=1}^{g}\Theta_{m_j}(\eta_j)
 &\simeq\cT(\diag(m_1,\ldots,m_g),\eta).
 \label{eq:theta-tensor}
\end{align}
The last isomorphism maps a pure tensor to the product in independent
variables. Linear independence of product bases and
Lemma~\ref{lem:theta-dim} prove surjectivity.
The functions in \eqref{eq:theta-basis} belong to $\Theta_5(0)$ and have
disjoint Fourier supports, so $V=\Theta_5(0)$.

\subsection{Division along a translated diagonal}
Put $b=e^{-2\pi}$ and define
\begin{equation}\label{eq:psi-product}
 \psi(u)=(1-e^{2\pi\ii u})
 \prod_{k=1}^{\infty}
 (1-b^k e^{2\pi\ii u})(1-b^k e^{-2\pi\ii u}).
\end{equation}
The sum of the deviations of the factors from one converges uniformly on
compact subsets, so this product defines an entire function. Away from
the zeros of the factors the product is nonzero. Reindexing gives
\begin{equation}\label{eq:psi-periods}
 \psi(u+1)=\psi(u),\qquad
 \psi(u+\ii)=-e^{-2\pi\ii u}\psi(u).
\end{equation}
Its zeros are exactly $\Lambda=\Z+\ii\Z$, and all are simple.

For $i\neq j$, set
\begin{equation}\label{eq:Bphi}
 B_{ij}=(e_i-e_j)(e_i-e_j)^{\mathsf T},\qquad
 \phi_{ij,c}(z)=\psi(z_j-z_i-c).
\end{equation}
The function $\phi_{ij,c}$ satisfies the transformation laws
\eqref{eq:T-real}--\eqref{eq:T-imag} with matrix $B_{ij}$ and phase
\begin{equation}\label{eq:zeta}
 \zeta_{ij,c}=
 \left(\tfrac12-c-\tfrac{\ii}{2}\right)e_i+
 \left(\tfrac12+c+\tfrac{\ii}{2}\right)e_j.
\end{equation}
These transformation laws make sense even though $B_{ij}$ itself is not
positive definite.

\begin{lemma}[Division and kernel dimension]\label{lem:division}
Suppose $F\in\cT(A,\eta)$ vanishes identically on $z_j=z_i+c$.
Then it has a unique factorization
\begin{equation}\label{eq:division}
 F=\phi_{ij,c}G,
\end{equation}
where $G$ is entire and satisfies the same transformation laws with
matrix $A-B_{ij}$ and phase $\eta-\zeta_{ij,c}$.
If $A-B_{ij}>0$, the space of such $F$ has dimension $\det(A-B_{ij})$.
\end{lemma}
\begin{proof}
Quasiperiodicity propagates the vanishing condition to every hyperplane
$z_j-z_i-c\in\Lambda$. Near a point of one such hyperplane, use
$u=z_j-z_i-c-\lambda$ as a coordinate. Taylor expansion gives
$F=uF_1$ and $\phi_{ij,c}=u\phi_1$ with $\phi_1$ nonzero locally.
Hence the quotient is holomorphic everywhere. Its transformation laws
follow by division of the two multipliers. Conversely, multiplication by
$\phi_{ij,c}$ maps every function with these transformation laws to a
function with the required vanishing. When $A-B_{ij}>0$,
Lemma~\ref{lem:theta-dim} gives the stated dimension.
\end{proof}

Two versions of repeated division will be used. For two parallel conditions
$z_2=z_1+c$ and $z_2=z_1+d$, with $c-d\notin\Lambda$, the zero
hyperplanes are disjoint, so their common kernel has dimension
\begin{equation}\label{eq:parallel-dim}
 \det(A-2B_{12}),\qquad A-2B_{12}>0.
\end{equation}
For the two conditions $z_1=z_2$ and $z_2=z_3$, their local defining
coordinates are independent at an intersection. A Taylor series vanishing
on both is divisible by their product. Thus the common kernel has dimension
\begin{equation}\label{eq:triple-intersection-dim}
 \det(A-B_{12}-B_{23}),\qquad A-B_{12}-B_{23}>0.
\end{equation}

\subsection{Surjectivity and the relations among three factors}
\begin{lemma}[Multiplication of two factors]\label{lem:two-product}
For $r,s\geq3$ and arbitrary $\alpha,\beta\in\C$, the ordinary
multiplication map
\begin{equation}\label{eq:two-product-map}
 \Theta_r(\alpha)\otimes\Theta_s(\beta)
 \longrightarrow\Theta_{r+s}(\alpha+\beta)
\end{equation}
is surjective.
\end{lemma}
\begin{proof}
Under \eqref{eq:theta-tensor}, the map restricts $F(z_1,z_2)$ to
$F(z,z)$. Lemma~\ref{lem:division} gives the kernel dimension
\begin{equation}\label{eq:two-product-kernel}
 \det\begin{pmatrix}r-1&1\\1&s-1\end{pmatrix}=rs-r-s.
\end{equation}
The matrix is positive definite for $r,s\geq3$. The rank is therefore
$r+s$, equal to the target dimension.
\end{proof}

\begin{lemma}[Relations among three factors]\label{lem:three-product}
Let $X=\Theta_r(\alpha)$, $Y=\Theta_s(\beta)$, and
$Z=\Theta_t(\gamma)$ with $r,s,t\geq5$. For ordinary multiplication,
\begin{equation}\label{eq:triple-kernel}
 \ker m_{XYZ}=(\ker m_{XY})\otimes Z+X\otimes(\ker m_{YZ}).
\end{equation}
\end{lemma}
\begin{proof}
Call the two spaces on the right $K_{12}$ and $K_{23}$. Their dimensions
are $t(rs-r-s)$ and $r(st-s-t)$. Their intersection consists of functions
vanishing on both diagonals, so \eqref{eq:triple-intersection-dim} gives
\begin{align}
 \dim(K_{12}\cap K_{23})
 &=\det\begin{pmatrix}r-1&1&0\\1&s-2&1\\0&1&t-1\end{pmatrix}
 \label{eq:triple-det}\\
 &=rst-rs-st-2rt+r+s+t.\label{eq:triple-det-value}
\end{align}
The matrix is positive definite: $B_{12}+B_{23}$ has eigenvalues
$0,1,3$, and $\diag(r,s,t)\geq5I$.
It follows that
\begin{equation}\label{eq:sum-kernel-dim}
 \dim(K_{12}+K_{23})=rst-r-s-t.
\end{equation}
The three-factor multiplication is surjective by
Lemma~\ref{lem:two-product}, so its kernel has this same dimension.
Both $K_{12}$ and $K_{23}$ are contained in that kernel, proving equality.
\end{proof}

\subsection{All open relations are generated by adjacent pairs}
Absorb the site shifts into the function spaces:
\begin{equation}\label{eq:Vj}
 V_j=\Theta_5(-5(j-1)a),\qquad
 T_j:V\longrightarrow V_j,\quad (T_ju)(z)=u(z+(j-1)a).
\end{equation}
For an interval $[i,j]$, let $\Pi_{[i,j]}$ be ordinary multiplication
of $V_i,\ldots,V_j$. Repeated application of
Lemma~\ref{lem:two-product} proves surjectivity and, in particular,
\begin{equation}\label{eq:Um}
 \im\mu_m=U_m:=\Theta_{5m}\!\left(-\frac{5a m(m-1)}2\right),
 \qquad \dim U_m=5m.
\end{equation}

For $m\geq3$, group the middle sites and apply
Lemma~\ref{lem:three-product} with
\begin{equation}\label{eq:group-three}
 X=V_1,\qquad Y=\im\Pi_{[2,m-1]},\qquad Z=V_m.
\end{equation}
Their degrees are $5,5(m-2),5$, so the hypotheses hold.
Pulling back along the surjection
$Q=I\otimes\Pi_{[2,m-1]}\otimes I$ yields
\begin{equation}\label{eq:kernel-recursion}
 \ker\Pi_{[1,m]}=
 (\ker\Pi_{[1,m-1]})\otimes V_m
 +V_1\otimes(\ker\Pi_{[2,m]}).
\end{equation}
For completeness, the preimage of a sum under a surjective linear map
is the sum of the preimages: if $Qv=a+b$, choose $u$ with $Qu=a$
and write $v=u+(v-u)$. The two preimages here are the kernels of the
corresponding compositions. Tensoring over $\C$ preserves these kernels.

Induction in \eqref{eq:kernel-recursion} shows that every relation among
the full products is generated by adjacent multiplication kernels.
Under $T_j\otimes T_{j+1}$, each such kernel is the image of the same
space $R=\ker\mu_2$: a common shift of the argument does not change
whether the product sum vanishes identically. Consequently
\begin{equation}\label{eq:all-open-relations}
 \ker\mu_m=J_m^{\op},\qquad B_m\simeq U_m.
\end{equation}
This proves \eqref{eq:background-open}. The argument so far holds for
any complex shift $a$.

\subsection{The closing relation removes the open quotient}
For $r=\sum_\alpha u_\alpha\otimes v_\alpha\in V^{\otimes2}$, put
\begin{equation}\label{eq:Fr}
 F_r(x,y)=\sum_\alpha u_\alpha(x)v_\alpha(y),\qquad
 R(c)=\{r:F_r(x,x+c)\equiv0\}.
\end{equation}
Thus $R=R(a)$, and $V^{\otimes2}$ is identified with $\cT(5I_2,0)$.
Division once gives
\begin{equation}\label{eq:Rdim}
 \dim R(c)=\det\begin{pmatrix}4&1\\1&4\end{pmatrix}=15.
\end{equation}
If $c-d\notin\Lambda$, division along two disjoint parallel diagonals gives
\begin{equation}\label{eq:Rintersection}
 \dim(R(c)\cap R(d))
 =\det\begin{pmatrix}3&2\\2&3\end{pmatrix}=5.
\end{equation}
The two matrices have eigenvalues $5,3$ and $5,1$, respectively,
so the dimension formula applies in both cases.

For $m\geq2$, define
\begin{equation}\label{eq:rhom}
 \rho_m:R\longrightarrow A_m:=\Theta_{10}(-5(m-1)a),\qquad
 \rho_m(r)(z)=F_r(z+(m-1)a,z).
\end{equation}
Its kernel is $R(a)\cap R((1-m)a)$. Since $a=\sqrt2$,
the two shifts differ by $ma\notin\Lambda$. Hence
\begin{equation}\label{eq:rho-rank}
 \rank\rho_m=15-5=10=\dim A_m.
\end{equation}
In particular, $\rho_m$ is onto.

Let $D_m\subset V^{\otimes m}$ be the relation space inserted on the
ordered closing pair $(m,1)$. Its spanning vectors are
\begin{equation}\label{eq:closing-vector}
 \sum_\alpha v_\alpha\otimes w_2\otimes\cdots\otimes w_{m-1}\otimes u_\alpha,
 \qquad \sum_\alpha u_\alpha\otimes v_\alpha\in R.
\end{equation}
Applying $\mu_m$ maps such a vector to
\begin{equation}\label{eq:closing-image}
 \rho_m(r)(z)\prod_{j=2}^{m-1}w_j(z+(j-1)a).
\end{equation}
For $m\geq3$, the middle products span
\begin{equation}\label{eq:middle-space}
 \Theta_{5(m-2)}\!\left(-\frac{5a(m-2)(m-1)}2\right).
\end{equation}
Multiplication of this space with $A_m$ is surjective by
Lemma~\ref{lem:two-product}, and its degree and phase add to those of
$U_m$. Thus $\mu_m(D_m)=U_m$. For $m=2$, the middle factor is absent
and the same conclusion follows directly from \eqref{eq:rho-rank}.
Using \eqref{eq:all-open-relations}, we conclude that
\begin{equation}\label{eq:cyc-quotient-zero}
 \frac{V^{\otimes m}}{J_m^{\cyc}}
 =\frac{V^{\otimes m}}{J_m^{\op}+D_m}
 \simeq\frac{U_m}{\mu_m(D_m)}=\{0\}.
\end{equation}
This proves \eqref{eq:background-cyc} and completes the background lemma.

\subsection{Verification of the finite matrix}
The one-variable recurrence \eqref{eq:coeff-recurrence} shows that an
element $f\in U_2=\Theta_{10}(-5a)$ is determined by its Fourier
coefficients $c_0(f),\ldots,c_9(f)$. The map
\begin{equation}\label{eq:fourier-coordinates}
 f\longmapsto\bigl(e^{\pi\ell^2/10}c_\ell(f)\bigr)_{\ell=0}^{9}
\end{equation}
is therefore an isomorphism $U_2\to\C^{10}$.
For $f_r(z)f_s(z+a)$, a contribution to frequency $\ell$ has
$x=5k+r$ and $y=\ell-x$ with $y\equiv s\pmod5$.
After the rescaling in \eqref{eq:fourier-coordinates}, that contribution is
\begin{equation}\label{eq:matrix-term}
 \exp\!\left[-\frac{\pi}{5}(x^2+y^2)+\frac{\pi\ell^2}{10}
                 +2\pi\ii ay\right]
 =\exp\!\left[-\frac{2\pi}{5}(x-\ell/2)^2+2\pi\ii ay\right].
\end{equation}
This is exactly the summand in \eqref{eq:M}. Thus $M$ represents
$\mu_2$ followed by a target isomorphism, giving $\ker M=R$ and
$\rank M=10$ as claimed.

\end{document}